\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,enumitem}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.7in,centering,headheight=14pt,headsep=17pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Local minimality of the hemisphere in arbitrary genus},pdfauthor={Anthony Andiles},pdfsubject={Filling area of the circle and the relative Pu inequality}}
\allowdisplaybreaks[2]
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\X}{\mathcal X}
\newcommand{\flatN}{\mathcal F}
\newcommand{\br}[1]{[\![#1]\!]}
\newcommand{\T}{\mathbb T}
\newcommand{\Id}{\mathrm{Id}}
\newtheorem*{thmF}{Theorem C}
\newtheorem*{smalld}{Corollary D}
\newtheorem*{pot}{Proposition E}
\newtheorem*{firstbad}{Proposition F}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}

\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\RP}{\mathbb{RP}}\newcommand{\Sph}{S^2}
\newcommand{\E}{\mathbb E}\newcommand{\Area}{\operatorname{Area}}\newcommand{\En}{\operatorname{En}}
\newcommand{\cof}{\operatorname{cof}}\newcommand{\sgn}{\operatorname{sgn}}\newcommand{\sech}{\operatorname{sech}}\newcommand{\dv}{\operatorname{div}}
\newcommand{\dd}{\mathrm d}\newcommand{\eps}{\varepsilon}\newcommand{\HS}{\mathrm{HS}}\newcommand{\one}{\mathbf 1}
\newcommand{\cE}{\mathcal E}\newcommand{\cT}{\mathcal T}\newcommand{\cM}{\mathcal M}\newcommand{\cA}{\mathcal A}\newcommand{\cI}{\mathcal I}
\newcommand{\ip}[2]{\langle #1,#2\rangle}\newcommand{\abs}[1]{\lvert #1\rvert}\newcommand{\norm}[1]{\lVert #1\rVert}

\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}\newtheorem{remark}[theorem]{Remark}\newtheorem*{question}{Open inequality}
\numberwithin{equation}{section}

\begin{document}
\title[Local minimality of the hemisphere]{Local minimality of the hemisphere\\ in arbitrary genus}
\author{Anthony Andiles}
\date{January 1, 2027}
\begin{abstract}
Let an orientable Riemannian surface fill the circle of length $2\pi$ isometrically. We prove that its area is at least $2\pi$, with equality only for the round hemisphere, if the prescribed boundary map to the equator extends to a sphere-valued map of Dirichlet energy at most $2\pi+\varepsilon$ for a universal $\varepsilon>0$. The result holds in every genus without a prescribed collar. We also prove local minimality under flat convergence of the currents induced by such surfaces in the injective hull of the circle. On the closed double we choose a comparison map by minimizing an error in the distances between pairs of points. An angular integration by parts and symmetry in the two points give a strict bound for the signed term in an area identity. A coarea argument on inverse images of great circles, followed by cutting and capping, passes from the energy hypothesis to the metric comparison. The unrestricted filling area conjecture remains open.
\end{abstract}
\maketitle
\section{Introduction}

Let $M$ be a compact connected oriented Riemannian surface, smooth up to its boundary, with one boundary circle $\gamma\colon\R/2\pi\Z\to\partial M$ parametrized by arclength and
\begin{equation}\label{eq:fill}
 d_M(\gamma(x),\gamma(y))=\min_{j\in\Z}\abs{x-y+2\pi j}.
\end{equation}
Call such an $M$ a \emph{filling}. The genus is arbitrary. Gromov's filling area conjecture \cite[\S2.2]{Gr} is $\Area(M)\ge2\pi$. For a Lipschitz map $h$ from a Riemannian surface to the unit sphere $\Sph\subset\R^3$ write $\En(h)=\frac12\int\abs{\dd h}^2$ for its energy, which depends only on the conformal class of the source.

\begin{thmA} There is a universal constant $\eps_0>0$, independent of the genus, with the following property. If a filling $M$ admits a Lipschitz map $h\colon M\to\Sph$ with $h(\gamma(x))=(\cos x,\sin x,0)$ and $\En(h)\le2\pi+\eps_0$, then $\Area(M)\ge2\pi$. Equality holds only for the round hemisphere.\end{thmA}

Throughout, the sphere has radius one, its distance is $\beta$, and $H$ is the closed northern hemisphere. We use the Hilbert--Schmidt norm for the energy. The double of the filling shows that $2\pi$ is a lower bound for the energy in Theorem~A. The smallness condition therefore concerns the conformal structure with its boundary parametrization. Within that marked conformal class the metric need only satisfy the filling hypotheses. For circumference $\ell$ the corresponding area bound is $\ell^2/(2\pi)$ by scaling.

The disk case follows from Pu's theorem \cite{Pu}. Bangert, Croke, Ivanov and Katz \cite{BCIK} proved the genus-one case via hyperelliptic surfaces. Z\"ust \cite[Theorem~1.2]{Zu} obtained an area estimate with a higher order error in a distance to the hemisphere for currents with a prescribed boundary neighborhood. The earlier paper \cite[Theorems~1 and~3, Corollary~2]{A} proves global comparison for a range of spherical caps, giving the sharp bound for a filling with a round collar of width $\arcsin(3/20)$, and local stability for integral currents at every proper cap. The constants in the latter assertion are allowed to depend on the cap. Here we work at the hemisphere itself and keep the underlying surface. Neither a genus bound nor a positive collar width enters the constants.

\paragraph{An application to changing topology.}
Remove finitely many open spherical disks $B(z_i,r_i)$ from $H$, where the closed disks of radii $2r_i$ are disjoint and contained in the interior. Attach a separate surface of any genus with one boundary to each new circle. Suppose the result is a filling and the punctured hemisphere in this description is conformally parametrized by the indicated round region, smoothly up to its boundary, with the given marking on the equator. Theorem~A applies whenever
\[
                         6\pi\sum_i r_i^2\le\eps_0 .
\]
Indeed outside the doubled disks use the identity to $H$. In each annulus replace the radius $s$ by $2(s-r_i)$ with the same direction. Map the attached piece constantly to $z_i$. The resulting map is Lipschitz. In the round coordinates the annular singular values are $2$ and $\sin(2(s-r_i))/\sin s\le1$. Thus the increase over the energy of the hemisphere is at most $3/2$ times the total area of the doubled disks, which gives the claim by conformal invariance. Neither the conformal structures of the attached pieces nor their number enter the estimate.

\subsection{Two further criteria}
An admissible closed surface is an oriented closed surface $X$ with a free orientation reversing isometric involution $\tau$ satisfying
\[
 \chi(X/\tau)\equiv1\pmod2,\qquad d_X(p,\tau p)\ge\pi\quad(p\in X).
\]
We specify the metric regularity in Definition~\ref{def:adm}. Maps to a sphere satisfying $y\tau=-y$ are called odd. The closed analogue of Theorem~A is Theorem~\ref{thm:closedA}. Its proof uses the following metric result.

\begin{thmB} There is a universal $\eta_0>0$ such that the following holds for every admissible closed surface $(X,g,\tau)$ of Definition~\ref{def:adm}. Suppose some map $y_0\colon X\to\Sph$, not necessarily continuous, satisfies $y_0\circ\tau=-y_0$ and $\abs{d(p,p')-\beta(y_0(p),y_0(p'))}\le\eta_0$ for all $p,p'$. Then $\Area(X)\ge4\pi$, with equality only for the round sphere. If in addition $\Area(X)\le4\pi+\eta_0$, there is an odd Lipschitz map $y\colon X\to\Sph$ of degree one after choice of orientation with $\Area(X)-4\pi\ge\frac18(\En(y)-4\pi)$.\end{thmB}

For the filling it suffices to have a map $y_0:M\to H$ preserving all distances up to a sufficiently small additive error and agreeing with the boundary parametrization up to the same error. See Section~\ref{sec:setting}. In fact a small \emph{unmarked} Gromov--Hausdorff distance suffices, as explained there.

We also give a criterion using only a current induced by the filling. Let $\T=\R/(2\pi\Z)$, $e_x=(\cos x,\sin x,0)$ and use the centered model of the injective hull \cite{Zu},
\[
 \X=\{f:\T\to\R:\Lip(f)\le1,\ f(x+\pi)=-f(x)\},\qquad
 G(y)_x=\arcsin(y\cdot e_x),\quad y\in H.
\]
The metric on $\X$ is the uniform distance. The map $G$ is isometric since the great circle through two points has an equatorial endpoint realizing their distance difference. Orient $M$ compatibly with the boundary map to $H$. Choose any nonexpanding $F:M\to\X$ extending $\gamma(x)\mapsto G(e_x)$, for instance
\begin{equation}\label{eq:canonical}
 F(p)_x=\tfrac12\big(d_M(p,\gamma(x+\pi))-d_M(p,\gamma(x))\big).
\end{equation}
The trace and both Lipschitz bounds follow from \eqref{eq:fill} and the triangle inequality. In the notation of \cite{A}, put
\[
 T=F_\#\br M,\quad S=G_\#\br H,\quad L=\flatN(T-S),\qquad
 D_2(T)=\int_\X \dist(f,G(H))^2\,\dd\mu_T(f).
\]
Here $\flatN$ is the real flat norm in $\X$ and $\mu_T$ is the inscribed Riemannian mass measure. We recall the conventions in Section~\ref{sec:flat}.

\begin{thmF}
There is a universal $a>0$ such that if $\min\{L,D_2(T)\}<a$ for one such $F$, then $\Area(M)\ge2\pi$, with equality only for the round hemisphere. More precisely, for the angular projection $\Pi:\X\to H$ of Lemma~\ref{lem:ang}, with $y=\Pi F$,
\begin{equation}\label{eq:bridge}
 0\le\En(y)-2\pi\le C\left((\Area(M)-2\pi)_+
           +\min\{L^{1/2},D_2(T)^{1/3}\}\right)
\end{equation}
for a universal $C$.
\end{thmF}

The estimate holds even when the current loses mass by cancellation. It bounds the energy of a map on the original surface. The conclusion concerns those surfaces and their areas. The proof makes no claim about the mass of general integral or real currents. In particular, the rational competitors of \cite[Theorem~4]{A} have different admissibility conditions.

\subsection{The argument}
Closing the surface replaces the boundary by an antipodal displacement constraint. On the closed surface we have a symmetric family of odd distance functions indexed by the surface itself. For a degree-one comparison map $y$ we first integrate over directions on the sphere. A singular divergence formula retains the entire signed fibre over each direction. We then select just one positive preimage as an anchor. All other sheets enter the error bound through the negative part of the Jacobian.

The main issue is a term coupling the antilinear derivative of $y$ to the error in the distance functions. We minimize a two-point functional to make this term depend on the traceless part of a symmetric two by two matrix. Its entries see only the second angular harmonic. A primitive in the angular variable gives a squared coefficient $1/4$, strictly below the limiting value $1/2$ needed for absorption. The resulting derivative is in the anchor variable. Symmetry exchanges the two variables on a product of identical good sets. This is the reason for using a closed surface.

To reach Theorem~A, inverse images of great circles first control distances on a large set. Long thin parts of a surface can still spoil uniform metric approximation. Section~\ref{sec:conf} removes them by a cut which costs less area to cap than it discards. Degree one survives the cut. Sections~\ref{sec:flat} and~\ref{sec:small} give the flat estimate and a related differential criterion. Sections~\ref{sec:green} and~\ref{sec:first} treat two issues concerning the remaining conformal classes. The neighborhood sizes in our theorems are qualitative.

\section{The double and the metric conventions}\label{sec:setting}
\begin{definition}\label{def:adm}
We work with compact connected oriented smooth surfaces without boundary. A metric may be a continuous Riemannian tensor off finitely many points, uniformly comparable to a smooth positive tensor on the whole surface. Use its length metric, completed at the exceptional points, and its area measure $\dd m$. The involution $\tau$ is smooth, free, orientation reversing, isometric and of order two. We call the pair admissible when it satisfies the two conditions in the introduction.
\end{definition}
The exceptional points impose no directional convention for lengths. A path through a point can be detoured in an arbitrarily small disk at an arbitrarily small extra cost. These conventions include finite assemblies with piecewise Lipschitz metrics as explained in Appendix~\ref{app:seams}. In particular we will glue round disks along boundary curves with corners.

A Lipschitz map with operator norm of the differential at most $c$ almost everywhere has Lipschitz constant at most $c$. Indeed, off the exceptional set one works on small coordinate balls where the metric varies by a factor arbitrarily close to one. The Euclidean assertion follows by mollification, and one then uses curve lengths and detours. We use Rademacher's theorem, the area formula, Stokes' theorem for Lipschitz pullbacks and the degree formula. The latter two follow also by chart smoothing and strong convergence of first derivatives in every finite $L^p$ with a uniform Lipschitz bound. For a degree-one map between closed oriented surfaces, almost every fibre is finite and consists of differentiability points with nonzero Jacobian, with signed count one. Indeed, the exceptional images are null by the area formula and the local index at an invertible differential is its determinant sign, by linear approximation on a small circle.

\subsection{The closed double}
\begin{lemma}\label{lem:double} Let $M_1,M_2$ be copies of a filling $M$ of genus $g$, let $X=M_1\sqcup M_2/(\gamma_1(x)\sim\gamma_2(x+\pi))$, and let $\tau$ exchange the copies. Then $X$ is a closed connected oriented surface with $\Area(X)=2\Area(M)$, $\tau$ is a free orientation reversing isometry, $\chi(X/\tau)=1-2g$, and $d_X(p,\tau p)\ge\pi$ for all $p\in X$.\end{lemma}
\begin{proof} On the seam $\tau\gamma_1(x)=\gamma_2(x)=\gamma_1(x-\pi)$, so $\tau$ is free. Orient $M_2$ oppositely. Then the gluing reverses boundary orientations and $\tau$ reverses orientation. $X/\tau$ is $M$ with opposite boundary points identified, which gives the Euler characteristic. Let $c$ be a path from $p$ to $\tau p$. In boundary normal coordinates the glued metric is continuous, and the exchange is smooth in the resulting smooth structure. By continuity in $p$ we may take $p$ off the seam. Approximation by piecewise smooth paths transverse to the seam with fixed endpoints changes length by arbitrarily little, by continuity of the tensor. Thus we may assume finitely many transverse crossings. The number $m$ of crossings is odd. Project $c$ to $M$. At the $j$th crossing the projected path arrives at some $\gamma(a_j)$ and continues from $\gamma(a_j+\pi)$. Let $\norm{\cdot}$ be the distance to $2\pi\Z$. By \eqref{eq:fill} the part between crossings $j$ and $j+1$ has length at least $\norm{a_{j+1}-a_j-\pi}$. The last and first parts join $\gamma(a_m+\pi)$ to $\gamma(a_1)$ through the image of $p$, so together they have length at least $\norm{a_1-a_m-\pi}$. Adding, $c$ has length at least $\norm{m\pi}=\pi$.\end{proof}

An excursion from the seam to the seam can be replaced by a shorter or equal seam arc. Consequently the intrinsic distance on either copy is unchanged, and for points on different copies the distance is the minimum over one crossing point of the sum of the two distances to that point. The same formulas hold for round hemispheres. They follow first for transverse paths, then by approximation.

Suppose $y_0:M\to H$ has additive distortion at most $\eta$ and boundary error at most $\eta$. Set the boundary values equal to $e_x$ exactly and use the negative of the resulting map on the other copy. The formulas just proved bound the distortion of this odd map by $6\eta$. For unmarked Gromov--Hausdorff distance tending to zero, choose maps of distortion tending to zero from correspondences. On the boundary any sequence of these maps admits a uniformly convergent subsequence, by a diagonal argument on a countable dense set and the distortion bound. The limit preserves distances. Its image is in the equator since each point of the image has a partner at distance $\pi$ in $H$. Such a circle map is a rotation or reflection. Composing with an isometry preserving $H$ therefore makes the boundary error tend to zero on the subsequence. Theorem~B and the rigidity argument below now give the asserted uniform neighborhood by contradiction.

\begin{lemma}\label{lem:parity} Let $X$ be a closed connected oriented surface with a free orientation reversing involution $\tau$. Every continuous odd map $h\colon X\to\Sph$ has $\deg h\equiv\chi(X/\tau)\pmod2$.\end{lemma}
\begin{proof} Let $Y=X/\tau$ and let $\bar h\colon Y\to\RP^2$ be induced by $h$. Let $a$ generate $H^1(\RP^2;\Z_2)$. Since $X\to Y$ is the orientation cover, $\bar h^*a=w_1(Y)$. The mod $2$ degree of $\bar h$ is $\ip{w_1(Y)^2}{[Y]}=\ip{w_2(Y)}{[Y]}=\chi(Y)\bmod2$ by Wu's formula. Approximate $h$ by smooth odd maps by smoothing in $\R^3$, antisymmetrizing and normalizing, which preserves the homotopy class for a sufficiently close approximation. Each inverse point of a regular value $[q]$ downstairs has exactly one lift mapping to $q$. Thus the two mod two degrees agree.\end{proof}

\subsection{Linear algebra and kernels}
For a linear map $A\colon T_pX\to T_zS^2$ of oriented Euclidean planes let $A=P+Q$ be its complex linear and antilinear parts, $A\!:\!B=\operatorname{tr}(A^TB)$, and use $\abs P^2=\frac12\abs P_{\HS}^2$, $\abs Q^2=\frac12\abs Q^2_{\HS}$, which are squared operator norms. Then
\begin{equation}\label{eq:lin} \det A=\abs P^2-\abs Q^2,\qquad \tfrac12\abs A_{\HS}^2=\abs P^2+\abs Q^2,\qquad \cof A=P-Q,\qquad P\!:\!Q=0.\end{equation}
For $q\in\Sph$, $z\ne\pm q$ and $\beta=\beta(z,q)$ let $e_q(z)\in T_z\Sph$ be the unit vector pointing to $q$. It is the gradient of $z\mapsto\arcsin(q\cdot z)=\frac\pi2-\beta$. Let $\E_q$ be the average over $q\in\Sph$ and $w(\beta)=\frac{2}{\pi\sin\beta}$. Then
\begin{equation}\label{eq:ker} \E_qw=1,\qquad 2\E_q[v(\beta)\,e_q\otimes e_q]=\E_q[v]\,I,\qquad \dv_z(w\,e_q)=4\delta_{-q}-4\delta_q,\end{equation}
\begin{equation}\label{eq:hess} \nabla_z\big(v(\beta)e_q\big)=-v'(\beta)\,e_q\otimes e_q-v(\beta)\cot\beta\;e_q^\perp\otimes e_q^\perp .\end{equation}
The last matrix is symmetric, since $v(\beta)e_q$ is a gradient field.

\subsection{A pullback formula}
For a Lipschitz $y:X\to\Sph$ with $J=\det\dd y$, a smooth vector field $V$ on $\Sph$ and Lipschitz $a$ on $X$, Stokes applied to $a\,y^*(\iota_V\dd A)$ gives
\begin{equation}\label{eq:piola}
 \int_X\ip{\dd a}{\cof(\dd y)^TV(y)}\,\dd m
 =-\int_X a\,(\dv V)(y) J\,\dd m .
\end{equation}
Here $\dd A$ is the sphere area form. The identity also holds for $V$ of class $C^1$ by approximation.

\section{An exact identity}\label{sec:id}
\begin{proposition}\label{prop:id} Let $X,\tau$ be as in Definition~\ref{def:adm}, where only the structure of $\tau$ is used. Let $y\colon X\to\Sph$ be an odd Lipschitz map of degree one, $\dd y=P+Q$, $J=\det\dd y$. For almost every $q\in\Sph$ let $F_q$ be an odd Lipschitz function on $X$, with $F_{-q}=-F_q$, uniformly bounded Lipschitz constants and jointly Borel values and differentials (using Borel representatives). Put
\[ b_q=F_q-\arcsin(q\cdot y),\qquad N=2\E_q\big[w\,e_q(y)\otimes\dd b_q\big],\qquad w=w(\beta(q,y(p))).\]
Then
\begin{equation}\label{eq:id}\begin{aligned}
 \Area(X)-4\pi={}&\int_X\big(1-\E_qw\abs{\dd F_q}^2\big)\dd m+\int_X\E_qw\abs{\dd b_q}^2\dd m+2\int_X\abs Q^2\dd m\\
 &+2\int_XN\!:\!Q\,\dd m+16\,\E_q\Big[\sum_{y(p)=q}\sgn J(p)\,F_q(p)\Big]-8\pi .
\end{aligned}\end{equation}\end{proposition}
\begin{proof} Let $H=2\E_q[w\,e_q(y)\otimes\dd F_q]$. By \eqref{eq:ker}, $H=\dd y+N$. By \eqref{eq:lin}, $H\!:\!\cof(\dd y)=2J+N\!:\!P-N\!:\!Q$. Also $\E_qw\abs{\dd F_q}^2=\frac12\abs{\dd y}_{\HS}^2+N\!:\!\dd y+\E_qw\abs{\dd b_q}^2$. Subtracting, and using $\frac12\abs{\dd y}^2_{\HS}-J=2\abs Q^2$,
\[ 1-H\!:\!\cof(\dd y)+J=\big(1-\E_qw\abs{\dd F_q}^2\big)+\E_qw\abs{\dd b_q}^2+2\abs Q^2+2N\!:\!Q .\]
Since $\int J=4\pi$, the identity follows once we know
\begin{equation}\label{eq:stokes} \int_XH\!:\!\cof(\dd y)\,\dd m=16\,\E_q\Big[\sum_{y(p)=q}\sgn J(p)F_q(p)\Big].\end{equation}
By the area formula, for almost every $q$ the sets $y^{-1}(\pm q)$ are finite and $y$ is differentiable with $J\ne0$ at their points. Fix such a $q$, with polar coordinates $(\beta,\phi)$ about $q$ and area form $\sin\beta\,\dd\beta\wedge\dd\phi$. The field $V=w\,e_q=-\frac{2}{\pi\sin\beta}\partial_\beta$ has $\iota_V\dd A=-\frac2\pi\dd\phi$. Pointwise $\ip{\dd F_q}{\cof(\dd y)^TV}\dd m=\dd F_q\wedge y^*(\iota_V\dd A)=-\frac2\pi\dd(F_q\,y^*\dd\phi)$ on $X\setminus y^{-1}\{\pm q\}$. In oriented coordinates remove disks of radius $r$ about the points of $y^{-1}\{\pm q\}$. On such a circle the distance of $y$ from the corresponding pole is bounded below by $c r$ by differentiability and invertibility at the center. Thus the tangential pullback $y^*\dd\phi$ is $O(1/r)$ and its integral is $2\pi\sgn J(p)$ at $p\in y^{-1}(q)$ and $-2\pi\sgn J(p)$ at $p\in y^{-1}(-q)$, while $F_q=F_q(p)+O(r)$. Stokes on the punctured domain follows by smoothing, or by using local angular lifts and cancellation on overlaps. The singularities are integrable. Letting $r\to0$ gives
\[ \int_Xw\ip{\dd F_q}{\cof(\dd y)^Te_q}\dd m=4\Big(\sum_{y(p)=q}-\sum_{y(p)=-q}\Big)\sgn J(p)F_q(p)=8\sum_{y(p)=q}\sgn J(p)F_q(p),\]
because $F_q\circ\tau=-F_q$ and $J\circ\tau=J$. Multiply by $2$ and average over $q$. Fubini applies since $\E_qw=1$.\end{proof}

\section{Metric comparison on the double}\label{sec:B}
To prove Theorem~B, let $\eta>0$ be a common upper bound for the distortion of the given odd map $y_0$ and for $\Area(X)-4\pi$. We will take $\eta_0$ to be a sufficiently small such threshold. Larger areas already give the strict assertion. There will be two parameters $\kappa,\delta\in(0,\frac1{10})$, chosen in this order and then fixed. $C$ denotes absolute constants, $C_\kappa$ constants depending only on $\kappa$, and $o(1)$ any quantity bounded by a function of $(\eta,\kappa,\delta)$, \emph{the same for all surfaces}, that tends to $0$ as $\eta\to0$ with $\kappa,\delta$ fixed.

\subsection{Symmetric distance functions} Let
\[ f(p,p')=\operatorname{clip}\tfrac12\big(d(p,\tau p')-d(p,p')\big),\]
where clip is the nearest point map to $[-\frac\pi2,\frac\pi2]$. Then $f$ is symmetric, odd in each variable, $1$-Lipschitz in each variable, and $f(p,p)=\frac\pi2$ since $d(p,\tau p)\ge\pi$. The hypothesis gives
\begin{equation}\label{eq:close0} \abs{f(p,p')-\arcsin(y_0(p)\cdot y_0(p'))}\le\eta .\end{equation}
We use repeatedly that $\abs{\arcsin(z\cdot z')-\arcsin(\zeta\cdot\zeta')}\le\beta(z,\zeta)+\beta(z',\zeta')$.

\subsection{A first comparison map} Take a finite $\tau$-invariant $\eta$-net $\{p_j\}$ and a $\tau$-invariant Lipschitz partition of unity $\{\varphi_j\}$ with $\varphi_j$ supported in the ball of radius $2\eta$ about $p_j$. Where $\varphi_j(p)>0$ we have $\beta(y_0(p_j),y_0(p))\le3\eta$. So $\sum\varphi_jy_0(p_j)$, normalized, is a continuous odd map within $7\eta$ of $y_0$. By Lemma~\ref{lem:parity} its degree is odd, so it is onto, and $y_0(X)$ is $7\eta$-dense. Choose a measurable selection $q\mapsto p_q$ with $\beta(y_0(p_q),q)\le8\eta$ and $p_{-q}=\tau p_q$. 
The selection is possible without measurability of $y_0$. Use finitely many points of $X$ with open $8\eta$-balls about their images covering $\Sph$, take the first available one on a Borel half and reflect. Define
\[ \Psi(p)=\E_q[f(p,p_q)\,q],\qquad y_1=\Psi/\abs\Psi .\]
Since $\E_q[\arcsin(q\cdot z)q]=\big(\int_0^1s\arcsin s\,\dd s\big)z=\frac\pi8z$, we get $\abs{\Psi-\frac\pi8y_0}\le9\eta$. So $y_1$ is odd, Lipschitz and within $C\eta$ of $y_0$. The component of $q$ orthogonal to $y_1$ is $\sin\beta\,e_q(y_1)$. For $\abs B_{\HS}=1$,
\[ \E_q\big[\sin\beta\,e_q(y_1)\otimes\dd_pf(p,p_q)\big]\!:\!B\le\E_q[\sin\beta\,\abs{B^Te_q}]\le\tfrac\pi4\cdot\tfrac1{\sqrt2},\]
because $\beta$ and the direction of $e_q$ are independent. Dividing by $\abs\Psi$ gives the first estimate below. For the second, test one target component against a unit vector $v$ and use $\E_q|q\cdot v|=1/2$. Thus
\begin{equation}\label{eq:y1} \tfrac12\abs{\dd y_1}_{\HS}^2\le1+C\eta,\qquad \operatorname{Lip}(y_1)\le\tfrac4\pi+C\eta .\end{equation}
Now $\deg y_1$ is odd and $4\pi\abs{\deg y_1}\le\int\frac12\abs{\dd y_1}^2_{\HS}\le(1+C\eta)(4\pi+\eta)$. So $\abs{\deg y_1}=1$, and we orient $X$ so that it is $1$. For a Borel set $U\subset\Sph$, $\abs U=\int_{y_1^{-1}(U)}J_{y_1}\dd m\le(1+C\eta)\,m(y_1^{-1}(U))$. Applying this to $U$ and its complement,
\begin{equation}\label{eq:push} \big|m(y_1^{-1}(U))-\abs U\big|\le C\eta .\end{equation}

\subsection{Choosing the comparison by a two-point minimum} Fix a smooth $\chi\colon[0,\infty)\to[0,1]$ with $\chi=0$ on $[0,1]$, $\chi>0$ on $(1,\infty)$, $\chi=1$ on $[2,\infty)$, $\abs{\chi'}\le2$. Put $w_\kappa(\beta)=w(\beta)\chi(\beta/\kappa)\chi((\pi-\beta)/\kappa)$. Then $c_\kappa:=\E_q[w-w_\kappa]\le4\kappa/\pi$. Let $W_\kappa(\cos\beta)=w_\kappa(\beta)/\sin\beta$, a smooth even function on $[-1,1]$ that is positive exactly for $\abs s<\cos\kappa$, and for $\abs\varphi\le\frac\pi2$, $\abs s\le1$ let
\begin{align*}
 \cM_\kappa(\varphi,s)&=\int_{\sin\varphi}^sW_\kappa(t)(\arcsin t-\varphi)\,\dd t\ \ge0,\\
 \cM(y)&=\iint_{X\times X}\cM_\kappa\big(f(p,p'),y(p)\cdot y(p')\big)\dd m\,\dd m' .
\end{align*}
Let $\cA$ be the set of odd maps $X\to\Sph$ with Lipschitz constant at most $2$. It contains $y_1$ and is compact in the uniform topology. Let $y$ minimize $\cM$ on $\cA$. Note that $\cM(Ry)=\cM(y)$ for $R\in O(3)$.

\emph{Claim 1. There is $R\in O(3)$ with $\sup_X\beta(Ry,y_1)=o(1)$.} Otherwise there are surfaces $X_i$ with closeness $\eta_i\to0$ for which it fails by a fixed amount. Put $u_i(q)=y^{(i)}(p_q)$. Since $d(p_q,p_{q'})\le\beta(q,q')+C\eta_i$, the maps $u_i$ are $2$-Lipschitz up to an error $C\eta_i$. A subsequence converges uniformly to a $2$-Lipschitz map $u$, and $\sup\beta(y^{(i)},u\circ y_1^{(i)})\to0$. As $\cM(y^{(i)})\le\cM(y_1^{(i)})\to0$, \eqref{eq:push} gives
\[ \iint_{\Sph\times\Sph}\cM_\kappa\big(\arcsin(q\cdot q'),u(q)\cdot u(q')\big)\dd q\,\dd q'=0 .\]
Hence $u(q)\cdot u(q')=q\cdot q'$ whenever $\abs{q\cdot q'}<\cos\kappa$. An orthonormal frame goes to an orthonormal frame, which defines $R'\in O(3)$ with $u=R'$ on the open set of $q$ at distance in $(\kappa,\pi-\kappa)$ from the frame vectors. For any other point the subset of that open set at distance in $(\kappa,\pi-\kappa)$ from it contains three linearly independent vectors. Testing their three inner products gives $u=R'$ everywhere. This contradicts the choice of the sequence.

Replace $y$ by $Ry$. Then $y$ is homotopic to $y_1$, so $\deg y=1$, and we put
\[ b(p,p')=f(p,p')-\arcsin(y(p)\cdot y(p')),\qquad \eta_1:=\sup\abs b=o(1). \]
By \eqref{eq:push}, $\big|\int\varphi(y)\dd m-\int_{\Sph}\varphi\,\dd A\big|\le o(1)\norm\varphi_{C^1}$ for $\varphi\in C^1(\Sph)$. The same weak convergence is uniform over any compact family in $C^0$, by finite approximation. This applies also to the absolute values of the continuous truncated kernels below.

\emph{Claim 2. $\operatorname{Lip}(y)\le\frac32$ if $\kappa$ is small, and for every $p\in X$}
\begin{equation}\label{eq:gauge} \int_Xw_\kappa\,e_{y(p')}(y(p))\,b(p,p')\,\dd m(p')=0,\qquad w_\kappa=w_\kappa(\beta(y(p),y(p'))).\end{equation}
For $z\in\Sph$ let $\cM_p(z)=\int\cM_\kappa(f(p,p'),z\cdot y(p'))\dd m(p')$. Its gradient is $-\int w_\kappa e_{y(p')}(z)[f(p,p')-\arcsin(z\cdot y(p'))]\dd m(p')$ and its Hessian is
\[ \int w_\kappa\,e_{y(p')}\otimes e_{y(p')}\dd m(p')-\int[f(p,p')-\arcsin(z\cdot y(p'))]\,\nabla(w_\kappa e_{y(p')})(z)\,\dd m(p').\]

The first term is $2\pi(1-c_\kappa)I+o(1)$. The second is at most $C_\kappa(\eta_1+\beta(z,y(p)))$. So $\cM_p$ has Hessian at least $\pi I$ on a ball of radius $r_\kappa$ about $y(p)$ and gradient $o(1)$ at $y(p)$. It has a unique critical point $z(p)$ in the ball, and $\sup\beta(z,y)=o(1)$. Uniqueness gives $z\circ\tau=-z$.

For clarity, this argument uses a ball of radius below $\pi/4$. Strict convexity and the inward negative gradient at its boundary give existence, uniqueness and the stated closeness. Continuity of $z$ follows by uniqueness, since the zeros stay in the inner half of their respective balls.

We need a Lipschitz estimate with slack in the constraint defining $\cA$. No differentiation of the parameter $p$ is required. At a fixed $z_*$ the gradients for $p$ and $p_1$ differ by at most
\[
 d(p,p_1)\sup_{|v|=1}\int w_\kappa\abs{\ip{e_{y(p')}}v}\dd m(p')
 \le (8+o(1))d(p,p_1),
\]
where the vectors are evaluated at $z_*$ and the uniform angular mean of $|\cos\alpha|$ is $2/\pi$. For $p_1$ sufficiently close to $p$ the whole geodesic between $z(p)$ and $z(p_1)$ is within $o(1)$ of $y(p)$, by continuity (one may require $\beta(z(p_1),z(p))<\eta$). The Hessian there is bounded below by $(2\pi(1-c_\kappa)-o(1))I$. Integrate the Hessian along this geodesic, evaluating the gradient difference at $z_*=z(p_1)$. The length space property gives
\[
 \Lip z\le \frac{8+o(1)}{2\pi(1-c_\kappa)-o(1)}<\frac32
\]
for small fixed $\kappa$ and then small $\eta$.

Let $y_t(p)$ be the point at fraction $t$ of the short geodesic from $y(p)$ to $z(p)$. Put $\theta=\sup\beta(y,z)=o(1)$. For segment length $l\le\theta$ the transverse endpoint coefficients of the Jacobi field are $\sin((1-t)l)/\sin l$ and $\sin(tl)/\sin l$, with longitudinal coefficients $1-t,t$. The first differs from $1-t$ by $O(t\theta^2)$ by differentiating in $t$, and the second differs from $t$ by the same order. For $0\le t\le1/2$ this gives

\[ \operatorname{Lip}(y_t)\le(1-t+C\theta^2t)\cdot2+(t+C\theta^2t)\cdot\tfrac32\le2 .\]
So $y_t\in\cA$ and $\cM(y_t)\ge\cM(y)$. Differentiation under the integral is justified by the bounded truncated first derivative. Symmetry gives twice the first-variable variation, so convexity of $\cM_p$ and the critical point at $z(p)$ give $\frac{\dd}{\dd t}\cM(y_t)|_{t=0}\le-2\pi\int\beta(y,z)^2\dd m$. Hence $y=z$, which is the claim.

\subsection{The differential of the minimizing map}
The kernels vanish in neighborhoods of the singular directions. Scalar Lipschitz differentiation at fixed $p'$ and Fubini therefore justify differentiating \eqref{eq:gauge} at almost every $p$. This gives
\begin{equation}\label{eq:dgauge}\begin{gathered} N_*+K\,\dd y=0,\qquad N_*(p)=\frac1{2\pi}\int_Xw_\kappa\,e_{y(p')}(y(p))\otimes\dd_pb(p,p')\,\dd m(p'),\\ K(p)=\frac1{2\pi}\int_Xb(p,p')\,\nabla(w_\kappa e_{y(p')})(y(p))\,\dd m(p').\end{gathered}\end{equation}
$K$ is symmetric and $\abs K\le C_\kappa\eta_1=o(1)$. Write $K=k_0I+K_0$ with $K_0$ traceless and let $k=\abs{K_0}_{\rm op}$. For $\abs B_{\HS}=1$,
\[ \frac1{2\pi}\int w_\kappa\,(e_{y(p')}\otimes\dd_pf)\!:\!B\,\dd m(p')\le\frac1{2\pi}\int w_\kappa\abs{B^Te_{y(p')}}\dd m(p')\le\sqrt2\,(1-c_\kappa)+o(1).\]
The left side is $(N_*+(1-c_\kappa)\dd y)\!:\!B+o(1)$, so \eqref{eq:dgauge} yields the pointwise bound
\begin{equation}\label{eq:up} \tfrac12\abs{\dd y}_{\HS}^2=\abs P^2+\abs Q^2\le1+o(1).\end{equation}
Since $\int J=4\pi\ge\Area(X)-\eta$ and $1+o(1)-J$ is the sum of the nonnegative functions $1+o(1)-\frac12\abs{\dd y}_{\HS}^2$ and $2\abs Q^2$,
\begin{equation}\label{eq:iso} Y:=\int_X\abs Q^2\dd m=o(1),\qquad\int_X\abs{1-J}\,\dd m=o(1).\end{equation}

\subsection{Anchors and the fibre term} For almost every $q$ the fibre $y^{-1}(q)$ is finite, consists of points with $J\ne0$, and has signed count $1$. Choose measurably a point $\tilde q\in y^{-1}(q)$ with $J(\tilde q)>0$ and $(-q)^{\sim}=\tau\tilde q$. Let $S\subset X$ be the set of chosen points. To make this selection, decompose the positive regular set up to a null set into countably many Borel pieces of injectivity. For example, sort points in charts by a lower bound for the least singular value and a radius on which the linearization error at that point is less than half that bound times the distance. Subdivide into sets of smaller diameter and use compact exhaustion up to null sets. Invert the first available piece on a Borel half-sphere and reflect. Null sets of directions do not enter any integral. Then
\begin{equation}\label{eq:sel} \E_q[\varphi(\tilde q)]=\frac1{4\pi}\int_S\varphi\,J\,\dd m .\end{equation}
Apply Proposition~\ref{prop:id} with $F_q=f(\cdot,\tilde q)$, so that $b_q=b(\cdot,\tilde q)$. Let $T$, $\cE$ and $\Phi$ be the first term, the second term, and the sum of the last two terms in \eqref{eq:id}:
\[ T=\int_X(1-\E_qw\abs{\dd F_q}^2)\,\dd m\ge0,\qquad\cE=\int_X\E_qw\abs{\dd b_q}^2\dd m,\]
\[ \Area(X)-4\pi=T+\cE+2Y+2\int_XN\!:\!Q\,\dd m+\Phi .\]
If $y(p)=q$ then $F_q(p)-\frac\pi2=b(p,\tilde q)$, which vanishes for $p=\tilde q$. With $n(q)=\#y^{-1}(q)$,
\begin{equation}\label{eq:fib} \Phi\ge-16\,\eta_1\E_q[n-1]=-\tfrac4\pi\eta_1\int_X(\abs J-J)\,\dd m\ge-\tfrac8\pi\eta_1Y ,\end{equation}
since the negative part of $J$ is at most $\abs Q^2$.

\subsection{Control of exceptional sets} Let $\cT=T+\cE+Y$. By \eqref{eq:up}, $\cT\le C$. Let $t(p)=1-\E_qw\abs{\dd F_q}^2\ge0$ and $\epsilon(p)=\E_qw\abs{\dd b_q}^2$. From $\E_qw\abs{\dd F_q}^2=\frac12\abs{\dd y}^2_{\HS}+N\!:\!\dd y+\epsilon$ and $\abs N_{\HS}\le2\epsilon^{1/2}$,
\begin{equation}\label{eq:J} \abs{1-J}\le t+2\abs Q^2+4\epsilon^{1/2}+\epsilon,\qquad\text{so}\qquad\int_X\abs{1-J}\,\dd m\le C\cT^{1/2}.\end{equation}
Let $G$ be the set of $p\in S$ with $\abs{J(p)-1}\le\delta$ and $\abs{Q(p)}\le\delta$. Then
\begin{equation}\label{eq:bad} m(X\setminus G)\le\min\{C_\delta\,\cT,\ o(1)\}.\end{equation}
Indeed $\abs{J-1}>\delta$ forces $t+\abs Q^2+\epsilon\ge c\delta^2$ by \eqref{eq:J}. The set $\abs Q>\delta$ has area at most $Y/\delta^2$. Unselected points with $J\ge\frac12$ have area at most $2\int_{X\setminus S}\abs J\,\dd m=2\int_{\Sph}(n-1)\dd A\le4Y$. The $o(1)$ bound follows from \eqref{eq:iso} in the same way.

\subsection{Comparing the two anchor measures} We show
\begin{equation}\label{eq:cross} 2\int_XN\!:\!Q\,\dd m\ \ge\ -4\int_Xk\abs P\abs Q\,\dd m-\big(C\sqrt\kappa+C_\kappa\delta+o(1)\big)\cT .\end{equation}
Write $N=N_1+N_2+N_*$ with $N_1=2\E_q[(w-w_\kappa)e_q\otimes\dd b_q]$. By \eqref{eq:ker}, $\E_q(w-w_\kappa)\abs{Q^Te_q}^2=c_\kappa\abs Q^2$, so
\[ 2\Big|\int N_1\!:\!Q\Big|\le4\,\cE^{1/2}(c_\kappa Y)^{1/2}\le C\sqrt\kappa\,\cT .\]

The sphere average uses $J\one_S\,\dd m$ by \eqref{eq:sel}, whereas the minimum was taken using $\dd m$. Thus
\[
 N_2(p)=\frac1{2\pi}\int_X w_\kappa\,e_{y(p')}\otimes\dd_pb(p,p')\,
             (\one_S(p')J(p')-1)\,\dd m(p').
\]
On $G$ the last factor is at most $\delta$ in absolute value. Using \eqref{eq:sel} together with $J\ge1-\delta$ on $G$ and $w\ge2/\pi$, we obtain
\[
 \int_X\int_G |\dd_pb(p,p')|^2\,\dd m(p')\,\dd m(p)\le C\cE .
\]
In this and subsequent uses of \eqref{eq:sel}, null sets for differentiation can be discarded by Fubini since the selected anchor measure is absolutely continuous on $X$. On $X\setminus G$ the integrand defining $N_2$ is bounded by $C_\kappa$. Cauchy--Schwarz on $G$ and \eqref{eq:bad} on its complement give
\[
 \norm{N_2}_{L^2}\le C_\kappa\delta\,\cE^{1/2}+C_\kappa m(X\setminus G)
 \le (C_\kappa\delta+o(1))\cT^{1/2}.
\]
Indeed $m(X\setminus G)^2=o(1)\cT$ for fixed $\delta$. Finally $N_*=-K\dd y$ by \eqref{eq:dgauge}. The traceless symmetric part $K_0$ is antilinear, so

\[ 2\int N_*\!:\!Q=-2\int K_0P\!:\!Q-4\int k_0\abs Q^2\ge-4\int k\abs P\abs Q-4\,C_\kappa\eta_1Y .\]

This proves \eqref{eq:cross}.

\subsection{The second angular harmonic} We show
\begin{equation}\label{eq:key} \int_Xk^2\dd m\le\big(\tfrac14+C(\kappa+\delta)\big)\cE+o(1)\,\cT .\end{equation}
Fix $p$ and use polar coordinates $(\beta,\alpha)$ about $y(p)$ on $\Sph$, with $\alpha$ the direction from $y(p)$. By \eqref{eq:hess} the traceless part of $\nabla(w_\kappa e_q)$ is $\frac12s_\kappa\big(\begin{smallmatrix}\cos2\alpha&\sin2\alpha\\ \sin2\alpha&-\cos2\alpha\end{smallmatrix}\big)$ with $s_\kappa=w_\kappa\cot\beta-w_\kappa'$. So for a suitable measurably chosen angle $\psi$, with $\Theta=s_\kappa(\beta)\cos(2\alpha-\psi)$,
\[ k(p)=\frac1{4\pi}\int_Xb(p,p')\,\Theta(y(p'))\,\dd m(p').\]
Replacing $\dd m(p')$ by $J(p')\dd m(p')$ changes $k$ by at most $C_\kappa\eta_1\int\abs{1-J}\dd m\le o(1)\cT^{1/2}$, by \eqref{eq:J}. Now $\Theta=-\dv V$ for the angular field $V=-\frac12s_\kappa\sin\beta\sin(2\alpha-\psi)\,\hat e_\alpha$. Here $\hat e_\alpha$ denotes the unit angular vector. The cutoff makes $V$ smooth even at the poles. Formula \eqref{eq:piola} gives
\[ \frac1{4\pi}\int_Xb(p,\cdot)\,\Theta(y)\,J\,\dd m=\frac1{4\pi}\int_X\ip{\dd_{p'}b(p,p')}{\cof(\dd y(p'))^TV(y(p'))}\,\dd m(p').\]
On $G$ we have $\abs{\cof\dd y}_{\rm op}\le1+2\delta$. By Cauchy's inequality the part over $G$ is at most
\[ (1+2\delta)\Big(\frac1{4\pi}\int_{G}\one_{\rm far}\,w\,\abs{\dd_{p'}b(p,p')}^2\dd m(p')\Big)^{1/2}\Big(\frac1{4\pi}\int_X\frac{\abs V^2}{w}(y)\,\dd m\Big)^{1/2},\]
where $\one_{\rm far}$ restricts to $\kappa\le\beta\le\pi-\kappa$. The last factor squared is $\E_q[\abs V^2/w]+o(1)$, and
\begin{equation}\label{eq:quarter} \E_q\Big[\frac{\abs V^2}w\Big]=\frac\pi{32}\int_0^\pi s_\kappa^2\sin^4\!\beta\,\dd\beta\le\frac14+C\kappa .\end{equation}
Indeed without the cutoff $s=\frac4\pi\cos\beta/\sin^2\beta$, which gives $\frac\pi{32}\cdot\frac{16}{\pi^2}\cdot\frac\pi2=\frac14$. Where the cutoff varies, $s_\kappa^2\sin^4\beta\le C$, on a set of length $C\kappa$. The part over $X\setminus G$ is at most $C_\kappa m(X\setminus G)$, since $\abs{\dd_{p'}b}\le3$. Its square integrated over $p$ is at most $C_\kappa\,m(X\setminus G)^2\le o(1)\cT$ by \eqref{eq:bad}.

We now restrict the \emph{first} variable to $G$ as well. This costs only $\int_{X\setminus G}k^2\dd m\le C_\kappa\eta_1^2 m(X\setminus G)=o(1)\cT$. By symmetry of $b$ and of the weight, the squared first factor in the Cauchy--Schwarz estimate, integrated over these $p$, involves
\begin{align*}
 \frac1{4\pi}\iint_{G\times G}\one_{\rm far}\,w\,|\dd_{p'}b(p,p')|^2\,\dd m\,\dd m'
 &=\frac1{4\pi}\iint_{G\times G}\one_{\rm far}\,w\,|\dd_pb(p,p')|^2\,\dd m\,\dd m'\\
 &\le (1-\delta)^{-1}\cE .
\end{align*}
The last step inserts $J(p')\ge1-\delta$ and uses \eqref{eq:sel}. There is no exchange of a selected measure with an unweighted one across an uncontrolled fibre. Combining the estimates in $L^2$ yields
\[
 \norm{k}_2\le (1+2\delta)
   \left(\frac{1/4+C\kappa+o(1)}{1-\delta}\cE\right)^{1/2}
   +o(1)\cT^{1/2}.
\]
Squaring, using $\cE\le\cT$, proves \eqref{eq:key}.

\subsection{Absorption} By \eqref{eq:up}, $4k\abs P\abs Q\le\frac32\abs Q^2+\frac83k^2(1+o(1))$. Combining \eqref{eq:fib}, \eqref{eq:cross} and \eqref{eq:key},
\begin{align*}
 \Area(X)-4\pi&\ge T+\cE+2Y-\tfrac32Y-\tfrac83\cdot\tfrac14\,\cE-\big(C\sqrt\kappa+C_\kappa\delta+o(1)\big)\cT\\
 &=T+\tfrac13\cE+\tfrac12Y-\big(C\sqrt\kappa+C_\kappa\delta+o(1)\big)\cT .
\end{align*}
Choose $\kappa$, then $\delta$, then $\eta$ small. The result is
\begin{equation}\label{eq:final} \Area(X)-4\pi\ \ge\ \tfrac14\big(T+\cE+Y\big)\ \ge\ \tfrac18(\En(y)-4\pi),\end{equation}
since $\En(y)=\int J+2Y$.

\subsection{Rigidity}
If $\Area(X)=4\pi$ then $T=\cE=Y=0$. Formula \eqref{eq:J} gives $J=1$ almost everywhere. Hence $\dd y$ is a rotation almost everywhere, $y$ is nonexpanding, and almost every sphere point has precisely one preimage.

We give a metric argument to recover the inverse. For any $1$-Lipschitz scalar function $a$ on $X$, write $\bar a(q)=a(y^{-1}(q))$ on these singleton fibres. By \eqref{eq:piola} and the area formula,
\[
 \left|\int_{\Sph}\bar a\,\dv V\,\dd A\right|
 \le\int_X |V(y)|\,\dd m=\int_{\Sph}|V|\,\dd A.
\]
Thus the weak gradient of $\bar a$ has norm at most one and $\bar a$ has a $1$-Lipschitz representative. Its composition with $y$ agrees with $a$ almost everywhere by the area formula, hence everywhere by continuity. Applying this to the distance from any point gives $d(p,p')\le\beta(y(p),y(p'))$. This proves Theorem~B.

\begin{remark} The proof needs the limiting coefficient in \eqref{eq:key} to be smaller than $\frac12$. Its limiting upper bound is $\frac14$. Parity is used only through Lemma~\ref{lem:parity} in constructing the first comparison map. The constants $\kappa,\delta,\eta_0$ come partly from compactness in Claim~1, so the argument gives no numerical value for $\eta_0$.\end{remark}

\section{From energy to distances}\label{sec:conf}

\begin{theorem}\label{thm:closedA} There is a universal $\eps_*>0$ such that every admissible closed surface $X$ with an odd Lipschitz map $h\colon X\to\Sph$ of energy $\En(h)\le4\pi+\eps_*$ has $\Area(X)\ge4\pi$, with equality only for the round sphere.\end{theorem}

\begin{proof}[Theorem~\ref{thm:closedA} implies Theorem A] Take $\eps_0=\eps_*/2$. Given $h\colon M\to\Sph$ with $h(\gamma(x))=e_x:=(\cos x,\sin x,0)$, put $\hat h=h$ on $M_1$ and $\hat h\circ\tau=-h$ on $M_2$. At the seam point $\gamma_1(x)=\tau\gamma_1(x+\pi)$ both definitions give $e_x$. So $\hat h$ is odd and Lipschitz with $\En(\hat h)=2\En(h)$. Its degree is odd, so $\En(h)\ge2\pi$ always. By Theorem~\ref{thm:closedA} and Lemma~\ref{lem:double}, $2\Area(M)=\Area(X)\ge4\pi$. If $\Area(M)=2\pi$ then $X$ is the round sphere, $\tau$ is the antipodal map, and the seam is an antipodally symmetric curve of length $2\pi$. Each half joins antipodal points with length $\pi$, so every sufficiently short subarc lies on a great circle. Overlapping such subarcs show that the seam is a great circle, and $M$ is a hemisphere.\end{proof}

First work on a smooth admissible closed surface with a smooth odd map $h$, orienting $X$ so that $\deg h>0$. In the comparison below assume
\begin{equation}\label{eq:small}
 \En(h)\le4\pi+\eps,\qquad \Area(X)\le4\pi+\eps,
\end{equation}
where $\eps>0$ is sufficiently small. All rates are independent of the surface, of its injectivity radius and of $h$.

\subsection{Inverse circles}

\begin{lemma}\label{lem:crofton} $\deg h=1$. With $u=(\frac12\abs{\dd h}_{\HS}^2)^{1/2}$ and $J=\det\dd h$, we have $\int(u-1)^2\dd m\le2\eps$ and $\int(u^2-J)\,\dd m\le\eps$.\end{lemma}

\begin{proof} The degree is odd and $4\pi\deg h\le\En(h)<12\pi$. This gives $\deg h=1$ and the second bound. For $v\in\Sph$ let $C_v=v^\perp\cap\Sph$. The incidence function $(p,v)\mapsto h(p)\cdot v$ has nonzero $v$-gradient on its zero set. By Sard applied to projection of this set onto $v$, for almost every $v$ the map $h$ is transverse to $C_v$, and $h^{-1}(C_v)$ is a finite union of smooth closed curves, permuted by $\tau$. Orient them as a preimage. The antipodal map reverses the orientation of $\Sph$ and preserves that of $C_v$, and $\tau$ reverses that of $X$. So curves exchanged by $\tau$ have equal degree over $C_v$. A $\tau$-invariant curve has odd degree, because $h$ intertwines two free involutions of circles. The sum of the degrees over the circle equals the surface degree, by counting at a common regular value on the circle. Thus it is $1$. So there is an invariant curve. It contains some $p$ and $\tau p$, hence has length at least $2\pi$. Therefore $\operatorname{length}h^{-1}(C_v)\ge2\pi$ for almost every $v$. For a nonnegative weight $a(p,v)$, coarea on the incidence manifold gives
\[
 \E_v\int_{h^{-1}(C_v)}a(p,v)\,\dd s
 =\tfrac12\int_X\operatorname{avg}_{\nu\perp h(p)}a(p,\nu)|\dd h^T\nu|\,\dd m.
\]
Indeed the Jacobians of the projections onto $v$ and $p$ are $|\dd h^Tv|/\sqrt{1+|\dd h^Tv|^2}$ and $1/\sqrt{1+|\dd h^Tv|^2}$, respectively, and $2\pi/(4\pi)=1/2$. The second directional moment of $|\dd h^T\nu|$ is $u^2$. Hence

\begin{equation}\label{eq:crofton} 2\pi\le\E_v\operatorname{length}h^{-1}(C_v)=\tfrac12\int_X\operatorname{avg}_\nu\abs{\dd h^T\nu}\,\dd m\le\tfrac12\int_Xu\,\dd m ,\end{equation}
where $\nu$ runs over unit vectors of $T_{h(p)}\Sph$. Hence $\int(u-1)^2=\En(h)+\Area(X)-2\int u\le2(4\pi+\eps)-8\pi=2\eps$.\end{proof}

\begin{lemma}\label{lem:pairs} For $r=C\eps^{1/16}$ with a universal $C$ there is a $\tau$-invariant Borel set $T_1\subset X$ such that $m(X\setminus T_1)\le r$, $\int_{X\setminus T_1}\abs{\dd h}^2\dd m\le r$, the set $h(T_1)$ is $r$-dense in $\Sph$, every $q\in h(T_1)$ is a regular value with exactly one preimage, and $\abs{d(p,p')-\beta(h(p),h(p'))}\le r$ for all $p,p'\in T_1$.\end{lemma}
\begin{proof} By \eqref{eq:crofton} and Cauchy's inequality $\E_v\operatorname{length}h^{-1}(C_v)\le\frac12(4\pi+\eps)=2\pi+\frac\eps2$. Let $t$ be a unit tangent to $h^{-1}(C_v)$ and $\nu$ the normal of $C_v$. Then $\abs{\dd h(t)}\abs{\dd h^T\nu}=\abs J$, so as in \eqref{eq:crofton}
\[ \E_v\int_{h^{-1}(C_v)}\big|\abs{\dd h(t)}-1\big|\,\dd s=\tfrac12\int_X\operatorname{avg}_\nu\big|\abs J-\abs{\dd h^T\nu}\big|\,\dd m\le C\sqrt\eps\]

by Lemma~\ref{lem:crofton}. In detail, $\int|1-J|\le\int|1-u^2|+\int(u^2-J)\le C\sqrt\eps$. If $a\ge |b|$ are the signed singular values with $ab=J$, then $||\dd h^T\nu|-u|\le a-|b|\le\sqrt{2(u^2-J)}$. These estimates also cover rank loss. At incidences where the normal derivative vanishes the coarea weight and $J$ both vanish.

By Markov's inequality, for all $v$ outside a set of normalized measure $C\eps^{1/4}$ the map is transverse to $C_v$, $h^{-1}(C_v)$ has length at most $2\pi+\sqrt\eps$, and the integral on the left is at most $\eps^{1/4}$. Call these $v$ good. For good $v$ there is exactly one $\tau$-invariant curve $\Gamma_v\subset h^{-1}(C_v)$, of length $\ell\in[2\pi,2\pi+\sqrt\eps]$. Parametrize it by arclength $s$ and let $\vartheta(s)$ be a continuous angle of $h$ along $C_v$. Its total increment is $2\pi d$ with $d$ odd, its total variation is at most $2\pi+\sqrt\eps+\eps^{1/4}$, and so $d=\pm1$. We may take $d=1$. The negative variation is half the difference between total variation and $2\pi$. Adding twice this negative variation to $\int||\vartheta'|-1|$ gives the bound $\int\abs{\vartheta'-1}\dd s\le C\eps^{1/4}$. For $s_1,s_2\in[0,\ell]$ we have $|\vartheta(s_2)-\vartheta(s_1)-(s_2-s_1)|\le C\eps^{1/4}$. Extend the lift by $\vartheta(s+\ell)=\vartheta(s)+2\pi$. As the angular range on one period is less than $3\pi$, replacing $s_2$ by $s_2$ or $s_2\pm\ell$ makes the absolute increment the minor angle. The error on at most two periods is still $O(\eps^{1/4})$. Thus if $\Gamma_v(s_1),\Gamma_v(s_2)$ lie over $q,q'$,
\begin{equation}\label{eq:updist} d(\Gamma_v(s_1),\Gamma_v(s_2))\le\beta(q,q')+C\eps^{1/4}.\end{equation}
The set $\Sigma$ of regular values with exactly one preimage has complement of area at most $\int(\abs J-J)\dd m\le\eps$, up to a null set. For $q\in\Sigma\cap C_v$ the preimage $\tilde q$ lies on $\Gamma_v$, which maps onto $C_v$. Two independent uniform points $q,q'$ span a circle $C_v$ with $v$ uniform. So for all pairs outside a set of measure $C\eps^{1/4}$ we have $q,q'\in\Sigma$ and $v$ good, and \eqref{eq:updist} gives $d(\tilde q,\tilde q')\le\beta(q,q')+C\eps^{1/4}$. The pair $(q,-q')$ has the same circle and $(-q')^\sim=\tau\tilde q'$. So $d(\tilde q,\tau\tilde q')\le\pi-\beta(q,q')+C\eps^{1/4}$, and since $d(\tilde q',\tau\tilde q')\ge\pi$ we also get $d(\tilde q,\tilde q')\ge\beta(q,q')-C\eps^{1/4}$.

Let $S'\subset\Sigma$ be the set of $q$ for which these two bounds hold for all $q'$ outside a set of measure $\mu=C\eps^{1/8}$. Its complement has measure at most $\mu$, by Fubini, and $S'=-S'$. Given $q_1,q_2\in S'$ choose $q'$ within $C\mu^{1/2}$ of $q_2$ that is good for both. This gives $d(\tilde q_1,\tilde q_2)\le\beta(q_1,q_2)+C\mu^{1/2}+C\eps^{1/4}$. For the lower bound apply this to $q_1,-q_2$ and use $d(\tilde q_2,\tau\tilde q_2)\ge\pi$. Put $T_1=\{\tilde q:q\in S'\}$. Then $\int_{T_1}J=\abs{S'}\ge4\pi(1-\mu)$. By Lemma~\ref{lem:crofton}, $\int\abs{1-J}\le C\sqrt\eps$ and $\int_{X\setminus T_1}u^2\le4\pi+\eps-\int_{T_1}J$, which gives the two area and energy bounds. The complement of $S'$ has normalized area at most $\mu$, so $S'$ is $C\sqrt\mu$-dense. All assertions follow on increasing the universal constant in $r$.\end{proof}

\subsection{Removing small parts without creating shortcuts}
The next lemma is used only on smooth metrics. The widths of collars and the number of components of the cut need no uniform bound.

\begin{lemma}\label{lem:cut}
Let $r$ and $T_1$ be as in Lemma~\ref{lem:pairs}. Put $b=\sqrt r$, choose a finite invariant $r$-net $Z\subset T_1$ in $T_1$, and set $\rho=d_X(\cdot,Z)$. If $\max\rho>7b$, there is a compact connected invariant subsurface $X_0$ with piecewise smooth boundary such that
\begin{gather}
 \{\rho\le b\}\subset X_0\subset\{\rho\le7b\}, \qquad
 d_{X_0}(p,Z)\le 7b\quad(p\in X_0), \label{eq:cut1}\\
 \ell(\partial X_0)^2\le\pi\,m(X\setminus X_0),\qquad
 \int_{\partial X_0}|\dd h|_{\HS}\,\dd s\le C b. \label{eq:cut2}
\end{gather}
Capping each component by a round hemisphere of the same perimeter gives an admissible surface $X'$ with
\[
 \Area(X')\le \Area(X)-\tfrac12 m(X\setminus X_0).
\]
It has an odd map to $\Sph$ of additive distance distortion at most $C b$.
\end{lemma}
\begin{proof}
Write $A(s)=m\{\rho>s\}$ and $B(s)=\int_{\rho>s}|\dd h|_{\HS}\,\dd m$. On $[2b,6b]$ both are bounded above by $r$ by Lemma~\ref{lem:pairs} and Cauchy--Schwarz, and $A$ is positive. Since $\sqrt A$ and $B$ are decreasing, there is an interior point $s$ of differentiability of both at which
\[
 -(\sqrt A)'(s)\le\tfrac12,\qquad -B'(s)\le b .
\]
Indeed the two exceptional sets have lengths at most $2b$ and $b$, respectively.

\emph{A finite union of balls.}
We approximate the distance sublevel at this one scale. Choose $0<\sigma<\min(b/4,\operatorname{inj}(X)/10)$ and put $a=s-\sigma$. For small $0<u<\sigma/2$ take a finite invariant $u^2$-net $W$ in $\{\rho=a\}$, using ambient distance. For $s<t<s+u$ set
\[
 K_t=\{\rho\le a\}\cup\{d_X(\cdot,W)\le t-a\}.
\]
Then $\{\rho\le t-u^2\}\subset K_t\subset\{\rho\le t\}$. For the first inclusion follow a shortest path to $Z$ to level $a$ and use the net. Every point of $K_t$ reaches $Z$ in $K_t$ by a path of length at most $t$, first going to its ball center if necessary. In particular this construction keeps short connections even when a distance sphere has a complicated cut locus.

The inner set has no exposed boundary, and the new boundary consists of arcs of embedded small geodesic circles. For almost all $t$ intersections are transverse and there are no triple points. A tangency of distinct such circles forces the center distance to be $2(t-a)$, by the injectivity bound. At a triple point the gradients of the three distances are distinct unit vectors. Their two differences with the first are independent, so simultaneous equalities are isolated in the small-radius region and yield at most countably many exceptional radii. Transverse intersections at a fixed radius are finite by compactness. Hence the boundary is a finite union of disjoint piecewise smooth circles with nonzero sector angles.

Coarea for distance to $W$, restricted to $\rho>a$, now gives
\begin{align*}
 \int_s^{s+u}\ell(\partial K_t)\,\dd t
   &\le A(s-u^2)-A(s+u),\\
 \int_s^{s+u}\int_{\partial K_t}|\dd h|_{\HS}\,\dd s_X\,\dd t
   &\le B(s-u^2)-B(s+u).
\end{align*}
Indeed the swept set lies in $s-u^2<\rho\le s+u$ up to level sets of zero area. For small $u$, the two averages are bounded by $1.05\sqrt{A(s)}$ and $2b$. Markov's inequality allows a common regular $t$ with respective bounds $1.5\sqrt{A(s)}$ and $10b$, since $1.05/1.5+2/10<1$. Take $u$ small enough also that $A(s+u)\ge0.9 A(s)$. Then $1.5^2<0.9\pi$ and $X_0=K_t$ satisfies \eqref{eq:cut1}--\eqref{eq:cut2}.

\emph{Connectivity.}
The set $h(Z)$ is $3r$-dense by Lemma~\ref{lem:pairs}. On a minor arc from $h(z)$ to $h(z')$, $z,z'\in Z$, place at most $C/b$ successive intervals of length at most $b/2$. Approximate division points by $h(Z)$ to within $3r$, keeping the endpoints. The corresponding successive distances in $X$ are at most the interval lengths plus $7r$, hence at most $b$. Shortest paths between these points stay in $\{\rho\le b\}$. Summing gives
\[
 d_{X_0}(z,z')\le\beta(h(z),h(z'))+C b.
\]
Together with \eqref{eq:cut1} this proves connectedness.

\emph{Displacement and distance.}
Write $c_i$ for the boundary circles, $\ell_i$ for their lengths, and $D_i$ for the hemispheres. The added area is $\sum_i\ell_i^2/(2\pi)\le m(X\setminus X_0)/2$. Any cap excursion can be replaced by a boundary arc of no greater length, since the rim is isometric. This holds also for infinitely many excursions by replacement on the component intervals and continuity, or by approximation. Thus $d_{X'}=d_{X_0}\ge d_X$ on the core. An invariant $c_i$ would have length at least $2\pi$ by the displacement bound, whereas $\sum_i\ell_i\le\sqrt{\pi r}$. Hence the caps are paired. The boundary isometries extend to isometries of the round caps, giving a free orientation reversing involution.

For $p\in D_i$ a path to $\tau p$ first leaves the cap at $x\in c_i$ and last enters its partner at $\tau x'$ with $x'\in c_i$. The first and last lengths together dominate $d_{X'}(x',x)$ after applying $\tau$ to the last part. The whole length is at least
\[
 d_{X'}(x',x)+d_{X'}(x,\tau x')\ge d_{X'}(x',\tau x')\ge\pi.
\]
Every point of $X'$ lies within $C b$ of $Z$ since each cap has diameter at most $\ell_i/2$. On $Z$ the upper distance bound just proved and the original lower bound in Lemma~\ref{lem:pairs} give distortion at most $C b$. Choose nearest points of $Z$ equivariantly and use their $h$-values to obtain the asserted map.

\emph{Parity.}
The sum of the lengths of $h(c_i)$ is at most $10b$. Cone each such image to one of its points in a spherical disk of radius its length, using antipodally paired choices. The resulting continuous odd map $h':X'\to\Sph$ extends $h|_{X_0}$. The disks have total area $O(b^2)$. By the proof of Lemma~\ref{lem:pairs}, $h(T_1)$ has area $4\pi-o(1)$, so take a point there outside every disk. It has exactly one preimage under $h'$, in the interior of $X_0$, with local index $+1$. Thus $\deg h'=1$. Lemma~\ref{lem:parity} gives odd Euler characteristic downstairs. Appendix~\ref{app:seams} applies to the glued surface.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:closedA}]
Fix the metric threshold $\eta_0$ of Theorem~B, reducing it to at most one. Suppose $\Area_g X\le4\pi$ and an odd Lipschitz map has energy at most $4\pi+\eps/2$. Choose $\eps$ universally small so that $7b<\eta_0/40$, the distortion in Lemma~\ref{lem:cut} is below $\eta_0$, and $r<\eta_0/10$. We can take $\eps_*=\eps/2$.

Put $d_0=\eta_0/20$ and $v=\inf_p m_g(B_g(p,d_0/2))>0$ by compactness and full support. Use the smooth invariant majorants of Appendix~\ref{app:seams} to obtain $\tilde g\ge g$ with area increase less than $\min(\eps,v/4)$ and uniform distance increase less than $d_0/4$. The odd map can be smoothed preserving \eqref{eq:small} in $\tilde g$, by energy convergence, smoothing in $\R^3$, antisymmetrizing and normalizing. Majorization preserves the displacement bound. Use Lemma~\ref{lem:pairs} in this smooth metric and form $Z$ as above.

If every point has $\tilde g$-distance at most $2d_0$ from $Z$, the odd nearest-point comparison has distortion at most $4d_0+r+d_0/4<\eta_0$ in the original metric. Theorem~B gives the assertion, including rigidity. Otherwise there is a point of $\tilde g$-distance greater than $2d_0$ from $Z$. Its original $d_0/2$-ball is disjoint from $X_0$ in Lemma~\ref{lem:cut}. Thus the discarded $\tilde g$-area is at least $v$, and
\[
 \Area(X')\le \Area_g(X)+v/4-v/2<4\pi ,
\]
contradicting Theorem~B. The dependence of $v$ on the surface affects only the accuracy of approximation.
\end{proof}

\section{Flat distance and the energy of a filling}\label{sec:flat}
The purpose of this section is to deduce Theorem~C without making a choice of inverse sheet. We recall the angular projection of \cite[Lemma~5 and (2.5)--(2.9)]{A}, giving the needed calculations so that no stability or computer-assisted result from that paper is required.

\subsection{An angular projection}
Use polar coordinates $y=(t\cos\theta,t\sin\theta,\lambda)$ on $H$, with $t=\sin r$, $\lambda=\cos r$. In the oriented radial and angular orthonormal frame, set $\alpha=x-\theta$, $d_x^2=1-t^2\cos^2\alpha$ and
\[
 e=\nabla G_x(y)=(z,p)=\frac{(\lambda\cos\alpha,\sin\alpha)}{d_x}
       =(\cos\xi,\sin\xi),\qquad W=\frac{\lambda}{d_x^2}.
\]
In the interior $\dd\xi=W\dd x$, $W=\lambda+(t^2/\lambda)z^2$. Write $\langle\cdot\rangle$ for uniform $\xi$-average, equivalently $\E_x W(\cdot)$ with uniform $x$. At the pole use a regular frame.

\begin{lemma}\label{lem:ang}
There is a Lipschitz retraction in coordinates $\Pi:\X\to H$, $\Pi G=\Id$. For $f\notin G(\partial H)$ it is the unique interior solution of
\[
 2\langle e b\rangle=0,\qquad b_x=f_x-G_x(y).
\]
At this solution $K=2\E_x b_x\nabla(We)$ is symmetric traceless and $k=\norm K_{\op}$ satisfies
\begin{equation}\label{eq:k}
 k^2\le\frac{1-\lambda}{2(1+\lambda)},\qquad
 k\le C_0\,\rho(f)/\lambda,\qquad \rho(f)=\dist(f,G(H)).
\end{equation}
\end{lemma}
\begin{proof}
The derivative in $y$ of the left side is $K-\Id$ since $2\langle e\otimes e\rangle=\Id$. The two columns of $\nabla(We)$ divided by $tW/\lambda$ are
\[
 (3z^3-2z,(3z^2-1)p),\qquad(3z^2p,2z-3z^3).
\]
Indeed $\partial_r\log W=(t/\lambda)(2z^2-1)$, $\partial_r p=(t/\lambda)pz^2$. For longitude, the component derivative of $e$ is $W(p,-z)$, the frame contributes $\lambda(-p,z)$, and $\partial_\theta\log W=2t^2zp/\lambda$. Divide the longitude derivative by $t$. The columns give the asserted symmetry after averaging, using the moment equation.

Put $a=-\partial_x b=-\partial_x f-tp$. Then $\E_x ae=0$ by integration by parts since $\partial_x e=W(-p,z)$ in components. Also $\E_x p^2=1/(1+\lambda)$ by integration, so
\[
 \E_x a^2=\E_x|\partial_x f|^2-t^2\E_xp^2\le\lambda.
\]
By integration by parts the second column of $K$ is $-2\E_x Wea/t$. In $L^2(\dd x/(2\pi))$ project $Wz,Wp$ off $z,p$. The remainders are orthogonal by reflection, and each has squared norm $(1-\lambda)^2/(8\lambda)$. Indeed one subtracts $1/(4\E_x z^2)$ and $1/(4\E_x p^2)$ from $\langle Wz^2\rangle$ and $\langle Wp^2\rangle$, respectively. Bessel's inequality proves the first bound of \eqref{eq:k}. At the pole $K=0$ by continuity.

The profile inequalities give $\|f-G(e_x)\|_\infty=\pi/2-f_x$ by testing at $x$ and using the Lipschitz bound at $x$ and $x+\pi$. Thus $\|f\|_\infty<\pi/2$ off the rim profiles. Near the rim the vector field points inward since $\langle z f\rangle\le2\|f\|_\infty/\pi<1$ and $\langle z G_x(y)\rangle\to1$ by $G_x(y)=\arctan(tz/\lambda)$. Its index on a sufficiently large interior disk is one. At each zero its derivative is negative definite, so every zero is isolated of index one. This proves existence and uniqueness. The open set of profiles with norm less than $\pi/2$ is convex and dense in $\X$. Along segments in it,
\[
 (\Id-K)\dot y=2\langle e\dot f\rangle,\qquad
 |\dot y|\le\frac{\sqrt2}{1-1/\sqrt2}\|\dot f\|_\infty .
\]
Extend by continuity. The solution fixes spherical profiles in the sense $\Pi G=\Id$. Comparing with a nearest spherical profile gives $\|b\|_\infty\le(1+\Lip\Pi)\rho(f)$, so the column formulas prove the second bound of \eqref{eq:k}.
\end{proof}

On $M$ put $y=\Pi F$, $A=\dd y$, $J=\det A$. Off the rim preimage set
\[
 H_1=2\langle e\otimes\dd F_x\rangle=(\Id-K)A,\qquad
 Z_x=\dd F_x-H_1^Te,\qquad D=\int_M q\,\dd m,\quad q=1-\det H_1 .
\]
On the rim preimage put $H_1=Z=K=0$, $q=1$. There $J=0$ almost everywhere by the level set rule. In the interior the moment equation may be differentiated at fixed $x$ by the implicit function theorem with parameter in $L^2(\dd x)$. Indeed scalar difference quotients have a common bound, and Fubini and dominated convergence give differentiation into that space. Off the rim,
\begin{equation}\label{eq:point}
\begin{split}
 \det H_1&=(1-k^2)J,\qquad \tfrac12|H_1|_{\HS}^2\le1,\qquad |J|\le2,\\
 q&=\langle1-|\dd F_x|^2\rangle+\langle|Z_x|^2\rangle
                  +\tfrac12|H_1|_{\HS}^2-\det H_1\ge0 .
\end{split}
\end{equation}
This follows by $\langle e\otimes Z_x\rangle=0$ and $|\dd F_x|\le1$. The boundary trace gives $y_\#\br M=\br H$ by degree. Equivalently use a single stereographic chart and note that a compactly supported top dimensional cycle in the plane vanishes. In particular $\int_M J\,\dd m=2\pi$ and
\[
 \Area(M)-2\pi=D-\int_M k^2J\,\dd m .
\]

\subsection{Two tests of the signed current}
We use metric currents in the sense of Ambrosio and Kirchheim \cite{AK}. The real flat norm of a cycle $U$ is the infimum of $\mathbf M(B)+\mathbf M(C)$ over real decompositions $U=B+\partial C$ in $\X$, with ordinary mass. Thus
\begin{equation}\label{eq:flat}
 |U(l,p_1,p_2)|\le(\|l\|_\infty+\Lip l)\Lip(p_1)\Lip(p_2)\flatN(U)
\end{equation}
by the definition of boundary. On a rectifiable chart with metric differential $N$, $\mu_T$ is given by absolute multiplicity times area for the inner product whose unit ball is the maximal area ellipse in $\{N\le1\}$, with disjoint chart images up to null sets \cite{AK,Kir,Zu}. In particular
\begin{equation}\label{eq:mass}
 |T(l,p_1,p_2)|\le\Lip(p_1)\Lip(p_2)\int |l|\,\dd\mu_T .
\end{equation}
Indeed the two covector norms in that inner product are bounded by the corresponding Lipschitz constants, by metric differentiation. This suffices even if parts of the original parametrization cancel.

\begin{proof}[Proof of Theorem C]
Let $\lambda(f)=\Pi(f)_3$ and $\chi(s)=\min(1,(s-1)_+)$. For $0<v<1/4$ put
\[
 \psi_v=\chi(\lambda/v),\qquad
 \zeta_v=\psi_v\,(1-2 C_0^2\rho^2/v^2)_+ .
\]
Both have Lipschitz constant at most $C/v$, since the scalar truncated quadratic has slope bounded by $C/v$. Where $\zeta_v(F)>0$ one has $\zeta_v(F)\le1-2k^2$. If also $J\ge1/2$, then
\[
 1-\zeta_v(F)J\ge q+k^2/2 .
\]
For a linear map $B$ write $B^-$ for its antilinear part. Since $|H_1^-|_{\HS}^2\le q$, $A-H_1=KA$, and $|A|_{\HS}\le C$, this proves
\begin{equation}\label{eq:unif}
 0\le \tfrac12|A|_{\HS}^2-J=|A^-|_{\HS}^2\le C(1-\zeta_v(F)J).
\end{equation}
Elsewhere the rightmost parenthesis is at least $1/2$, giving the same estimate, including on the rim preimage and all negative sheets.

Take $(p_1,p_2)=p$ to be the stereographic coordinates of $\Pi$ from the south pole, oriented to give the area factor $a(p)=4/(1+|p|^2)^2$. Then $\int_M \zeta_v(F)J\,\dd m=T(a\zeta_v,p_1,p_2)$. The corresponding test on $S$ gives at least $2\pi-4\pi v$, since the strip of height $2v$ has area $4\pi v$. Testing $T-S$ by \eqref{eq:flat} gives
\[
 \int_M\zeta_v(F)J\,\dd m\ge 2\pi-4\pi v-CL/v .
\]
Alternatively $T(a\psi_v,p_1,p_2)=S(a\psi_v,p_1,p_2)$ by degree. Using \eqref{eq:mass} on the difference of weights, which is bounded by $2C_0^2\rho^2/v^2$, gives
\[
 \int_M\zeta_v(F)J\,\dd m\ge 2\pi-4\pi v-CD_2(T)/v^2 .
\]
Integrate \eqref{eq:unif} and take $v=\sqrt L$ or $v=D_2(T)^{1/3}$ whenever these choices are in range, taking a limit at zero. For a choice at least $1/4$, use $\En(y)\le C\Area(M)$ to obtain the corresponding estimate directly. This proves \eqref{eq:bridge}. If $\Area(M)\le2\pi$ and either error is sufficiently small, Theorem~A now applies to $y$. 
\end{proof}

For example, $D_2(T)\le\int_M\rho(F)^2\dd m$ by metric differentiation and cancellation. Thus the same conclusion holds with a small mean square integral in the source. A map $F$ taking values in a uniformly small neighborhood of $G(H)$ also suffices, since one need only consider area at most $2\pi$.

\section{A differential criterion}\label{sec:small}
The first moment defect $D$ from Section~\ref{sec:flat} is computed on $M$ before any cancellation. We prove the estimate needed at the rim, including the changes of multiplicity.
\begin{smalld}
With a universal constant, $\En(\Pi F)-2\pi\le CD$. Consequently every filling with sufficiently small $D$ has area at least $2\pi$, with equality only for the round hemisphere.
\end{smalld}
\begin{proof}
We prove
\begin{equation}\label{eq:kD}
                    \int_M k^2\,\dd m\le C D.
\end{equation}
By \eqref{eq:point} the squared Hilbert--Schmidt norm of the antilinear part of $A$ is at most $C(q+k^2)$, as in \eqref{eq:unif}. The same estimate holds on the rim since $q=1$ there. Thus \eqref{eq:kD} and degree give the energy estimate, and Theorem~A applies.

\emph{Good points.}
By degree and the area formula, the regular multiplicity $N$ over almost every interior point satisfies $N=1+2n_-$, where $n_-$ counts negative preimages. Since $|J|\le2q$ on $J<0$,
\[
 \int_H (N-1)\,\dd A_H\le4D .
\]
Keep the regular positive singletons with $q\le1/2$. On these points $J\ge1/2$ and $A^{-1}$ is bounded. The remaining set has area at most $CD$, since $q>1/2$ pays for itself in $D$ and on the set $N>1$ we have $N\le3(N-1)/2$. As usual the null set of target exceptions costs no source area where $J\ge1/2$.

\emph{Signed sums.}
For a scalar or target tensor along $y$, use a hat for the signed sum over its fibre. For a source one-form $\alpha$ define a measure-valued one-form $y_\#\alpha$ in the target interior by
\[
 \int_H y_\#\alpha\wedge\omega=\int_M\alpha\wedge y^*\omega
\]
for compactly supported smooth one-forms $\omega$. Stokes gives $y_\#\dd f=\dd\widehat f$ for Lipschitz $f$. This definition includes contributions of rank one. For fixed anchor $x$ put $\mathcal Z_x=y_\# Z_x$ and $\mathcal K=\widehat K$. Since $\dd b_x=Z_x-e^T K\dd y$,
\begin{equation}\label{eq:curl}
 \dd\widehat b_x=\mathcal Z_x-e^T\mathcal K,\qquad
 \dd\mathcal Z_x=\dd(e^T\mathcal K),\qquad
 \E_x W e\otimes\mathcal Z_x=0 .
\end{equation}
Here $e^T\mathcal K$ is a one-form. For the first identity the term with two factors of $\dd y$ uses the signed Jacobian, so its pushforward is the signed sum even at a fold. The last identity follows from the vanishing moment on the source. These assertions are distributional, with integration in $x$ allowed by Fubini on compact subsets of the target interior.

Write $\mathcal K=K_g+K_b$ for the kept and discarded contributions. We have $|K_g|_{\op}\le1$, $\int_H|K_b|_{\op}\,\dd A_H\le CD$. The positive measure $\mu=\E_x W|\mathcal Z_x|$ satisfies
\begin{equation}\label{eq:mu}
 \mu\le\mu_2\,\dd A_H+\mu_1,\qquad
 \int_H\mu_2^2\,\dd A_H+\mu_1(H^\circ)\le CD .
\end{equation}
Indeed the kept density of $\mathcal Z_x$ is $Z_xA^{-1}$ on the corresponding targets. Use Jensen's inequality with $W\dd x/(2\pi)$, \eqref{eq:point} and change of area. On the rest use boundedness of $Z_x,A$ before pushing forward and $\E_xW=1$.

\emph{Two harmonics.}
In the radial frame write $\mathcal K=\left(\begin{smallmatrix}a&c\\c&-a\end{smallmatrix}\right)$ and $B=*\dd^\nabla\mathcal K$ (the curl of the vector-valued one-form). From $\nabla e=-(t/\lambda)\cos\xi\, e^\perp\otimes e^\perp$ one obtains
\begin{equation}\label{eq:four}
 *\dd(e^T\mathcal K)=e^TB+
 \frac{t}{2\lambda}(c\cos\xi-a\sin\xi+c\cos3\xi-a\sin3\xi).
\end{equation}
Indeed $\det(e^\perp,\mathcal K e^\perp)=-c\cos2\xi+a\sin2\xi$. Multiply by $2We$ and average in $x$. On the left use $\dd\mathcal Z_x$ from \eqref{eq:curl}. The derivative on the test function disappears by the zero moment in \eqref{eq:curl}, leaving only derivatives of $We$, bounded by $CW/\lambda$. Hence
\[
 B+\frac{t}{2\lambda}(c,-a)
 \quad\text{is a measure of variation bounded by }C\mu/\lambda .
\]
This expression extends distributionally through the pole by doing the projection in a smooth frame. In fact the first moment of the term involving $\nabla e$ is smooth in its coefficients there.

In a smooth oriented isothermal frame $E_1,E_2$ write $f=a+ic$ for the components in that frame. With $\nabla E_1=\Omega E_2$ the complex combination $-B_2+iB_1$ equals
\[
 (E_1-iE_2+2i(\Omega(E_1)-i\Omega(E_2)))f .
\]
This follows by applying the covariant derivative to each column. The added zeroth order term is $(t/(2\lambda)) f$ in the radial frame. Under a frame rotation by $\varphi$, $f$ transforms by $e^{-2i\varphi}$ and the vector combination by $e^{-i\varphi}$. Thus its coefficient in the smooth frame is smooth across the pole, since $t$ times the radial unit vector is smooth there.

Use stereographic coordinates and dilate disks of radius $s=c_0\lambda(z_0)$ to unit size in the outer region $t\ge1/2$, with $c_0$ fixed sufficiently small. Let $\nu$ be the transported restriction of $\mu$ divided by $s^2$. In the new coordinates, without changing the amplitude of $f$,
\begin{equation}\label{eq:res}
 \partial_z f+L_0 f=\eta,\qquad |\eta|\le C\nu,\qquad
 \left|\int f\psi\,\dd x_1\dd x_2\right|\le C\|\psi\|_{C^1}\nu(\mathbb D)
\end{equation}
for smooth tests supported in the unit disk $\mathbb D$. The first estimate follows from the preceding equation since the rescaled first order operator contributes a factor $s$ and $\lambda\asymp s$. The coefficient $L_0$ has bounded $C^1$ norm. For the last estimate project \eqref{eq:four} against $2W\cos3\xi$ and $2W\sin3\xi$. The $B$ term vanishes even in distributions since the averaged multiplier is identically zero. Multiply by $2\lambda/t$ and integrate by parts against the rescaled test using \eqref{eq:curl}. Derivatives of the third harmonic weights are bounded by $CW/\lambda$ by the formulas for $W$ and $e$, and $\lambda/t$ absorbs the test derivative cost $1/s$. Frame changes and the smooth area density have bounded derivatives after rescaling. Both estimates hold also on fixed interior disks away from the pole. On a fixed pole disk the first holds throughout and the last on a surrounding compact annulus.

\emph{Summation.}
On a slightly smaller disk solve $\partial_z h_0=L_0$ by convolving a cutoff of $L_0$ with $1/(\pi\bar z)$. The local $C^1$ norm of $h_0$ is bounded by putting the derivatives on the data. Then $e^{h_0}f$ is the sum of the Cauchy transform of a cutoff of $e^{h_0}\eta$ and an antiholomorphic function where that cutoff equals one. The transform has $L^1$ norm at most $C\nu(\mathbb D)$ by local integrability. The antiholomorphic summand is bounded by $C\nu(\mathbb D)$ on the half disk by taking smooth radial averages of fixed small radius and using the last estimate in \eqref{eq:res} on $e^{h_0}$ times the test. On the pole disk use averages along an interior circle in the annulus, then the maximum principle inside the circle. Thus, on a uniformly smaller disk,
\[
 |f(z)|\le C\nu(\mathbb D)+C\int_{\mathbb D}|z-w|^{-1}\dd\nu(w)
 \quad\text{almost everywhere}.
\]
By \eqref{eq:mu} and Young's inequality for the truncated kernel, the right hand side splits into an $L^2$ part controlled by the rescaled $\mu_2$ in $L^2$ and an $L^1$ part controlled by the rescaled $\mu_1$ in total mass. Subtract $K_b$ into the latter part. If $0\le x\le1$ and $x\le p+q'$ with $p,q'\ge0$, then $x^2\le p^2+2q'$ by multiplying by $x$. Apply this to $|K_g|_{\op}$ and undo dilation to get
\[
 \int_{\rm smaller}|K_g|_{\op}^2\,\dd A_H
 \le C\left(\int_{\rm larger}(\mu_2^2+|K_b|_{\op})\,\dd A_H
                              +\mu_1({\rm larger})\right).
\]
On each dyadic height band use a grid of mesh a small fixed multiple of the band height, completing by finitely many disks on the compact interior. The larger disks have bounded overlap because intersecting bands of their centers have comparable height at a common point. Summing and using $J\ge1/2$ on the kept source points gives \eqref{eq:kD}, since the discarded area is $O(D)$ and $k$ is bounded everywhere.
\end{proof}

In fact $0<D$ sufficiently small forces strict inequality. On the round hemisphere every nonexpanding extension is $G$. Indeed evaluation at $x$ and the bounds from $e_x,e_{x+\pi}$ give
\[
 \pi/2-\beta(p,e_x)\le F(p)_x\le-\pi/2+\beta(p,e_{x+\pi}).
\]
Both endpoints equal $G(p)_x$. Thus $K=0$ and $D=0$ in the equality case.

\section{A conformal sufficient condition}\label{sec:green}
We record a separate comparison on a closed Riemann surface $X$ with free antiholomorphic involution $\tau$. For each $p'$ let $u(p,p')$ be harmonic in the first variable off $p',\tau p'$, odd under $\tau$, and have singularity $-\log|z-z(p')|$ at $p'$ in conformal coordinates. It is the difference of the two normalized Green functions with opposite poles, with normalization
\[
 -\Delta u(\cdot,p')=2\pi(\delta_{p'}-\delta_{\tau p'})
\]
in the distributional area pairing. It is independent of the invariant conformal metric, by uniqueness. Define
\[
 \cI(X)=\inf_\nu\sup_{p\in X}\int_X\cosh u(p,p')\,\dd\nu(p')
\]
over Borel probability measures, with the kernel infinite at either pole. A smooth probability has bounded potential, by the locally integrable inverse-distance singularities and compactness.

\begin{pot}
For every smooth invariant conformal metric with displacement at least $\pi$,
\[
 \Area(X)\ge \frac{2\pi^2}{\cI(X)} .
\]
On the sphere with its free real structure, $\cI=\pi/2$.
\end{pot}
\begin{proof}
Fix $p'$ and abbreviate the dipole by $u$. Integration over a superlevel set excluding a small disk at the positive pole gives $\int_{\{u=t\}}|\nabla u|\,\dd s=2\pi$ for regular $t$. By coarea,
\[
 \int_X\sech(u)|\nabla u|^2\dd m=2\pi\int_{\R}\sech t\,\dd t=2\pi^2 .
\]
Take $F=f(\cdot,p')$ from Section~\ref{sec:B}. It is odd, $1$-Lipschitz and $F(p')=\pi/2$. Integrating by parts off the poles and taking limits gives
\[
 2\pi^2=\int_X\ip{\nabla F}{\nabla u}\dd m
 \le \int_X|\nabla u|\dd m\le
 (2\pi^2)^{1/2}\left(\int_X\cosh u\,\dd m\right)^{1/2}.
\]
Integrate the resulting lower bound for $\int_X\cosh u\,\dd m$ against $\nu$, apply Tonelli and take the infimum. For the spherical pair in antipodal coordinates $u=\log\cot(\beta/2)$, hence $\cosh u=1/\sin\beta$. The round probability gives the constant potential $\pi/2$, and the spatial round mean of every potential equals $\pi/2$.
\end{proof}

For a torus $X_L=\R^2/(L\Z\times 2\pi\Z)$ with $\tau(x,\theta)=(x+L/2,-\theta)$ the quotient is a Klein bottle. For each pole the angular mean $U$ of $u$ satisfies
\[
 -U''=\delta_{x'}-\delta_{x'+L/2},\qquad U(x+L/2)=-U(x).
\]
It has slopes $\pm1/2$ and extrema $\pm L/8$. By Jensen the spatial mean of the kernel for that pole is at least $\sinh(L/8)/(L/8)$. Averaging over any pole law gives the same lower bound for the supremum, hence for $\cI(X_L)$. It exceeds $\pi/2$ for $L\ge14$.

\begin{question}
Does $\cI(X)\le\pi/2$ hold whenever $\chi(X/\tau)$ is odd?
\end{question}
An affirmative answer would imply the circle filling bound by smooth approximation and doubling. No identification of this minimax problem with minimization of a quadratic energy of measures is required for Proposition~E.

\section{Compactness at a first failure}\label{sec:first}
Call the assertion $\Area(X)\ge4\pi$ for all admissible pairs the closed inequality. It implies the circle filling bound, and we use only this implication. The genus upstairs is even since $\chi(X/\tau)=1-\operatorname{genus}(X)$. Genus zero is covered by Pu's inequality \cite{Pu} and smooth approximation.

\begin{firstbad}
Suppose the closed inequality fails. Let $G$ be the least genus upstairs at which it fails, and $a<4\pi$ the infimum of area over admissible pairs of that genus.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item In a smooth admissible pair of genus $G$ and area below $4\pi$, every noncontractible closed curve has length at least $\big(\frac\pi2(4\pi-\Area(X))\big)^{1/2}$.
\item There is a conformal pair $(X_*,\tau_*)$ of this genus for which the infimum over smooth admissible metrics in that conformal class is $a$.
\item Every odd Lipschitz map from this pair to $\Sph$ has energy at least $4\pi+\eps_*$, with $\eps_*$ from Theorem~\ref{thm:closedA}.
\end{enumerate}
\end{firstbad}
\begin{proof}
Take a shortest noncontractible loop $c$, necessarily a simple closed geodesic, of length $l$. We can assume $l<2\pi$. Then $c\ne\tau c$ as sets, since an invariant circle has length at least $2\pi$. Two distinct shortest noncontractible geodesics meet at most once. Indeed any subarc of length at most $l/2$ is minimizing, since a shortcut would yield two loops of length less than $l$ of which at least one is noncontractible. At two intersections take a shorter arc on each geodesic. Their lengths agree. If the resulting loop is essential, rounding a transverse corner contradicts minimality. Otherwise one arc can replace the other in the original loop, and again one rounds a corner. Tangencies would force coincidence by geodesic uniqueness. The intersections of $c$ and $\tau c$ are paired freely, so there are none.

Cut along both curves and cap all four boundary circles with round hemispheres. The added area is $2l^2/\pi$. As in Lemma~\ref{lem:cut}, the involution extends freely and the displacement condition holds in each invariant component. Indeed paths between old points project back after cap excursions are replaced. The quotient Euler characteristic has increased by two, so some quotient component has odd Euler characteristic. Its orientation cover $X_1$ is connected. Its genus is less than $G$. Otherwise the remaining components upstairs would have total Euler characteristic at least four, since the total has increased by four. There are at most three components, so two others would be spheres. Each sphere requires at least two of the caps, since the original curves were essential. This would leave none for $X_1$, which is impossible. Consequently $4\pi\le\Area(X_1)\le\Area(X)+2l^2/\pi$. This proves (i).

By Appendix~\ref{app:seams} take a smooth minimizing sequence. All its essential lengths are bounded below away from zero after dropping finitely many terms. A short geodesic in the uniformizing hyperbolic metric would have a conformal annulus of arbitrarily large modulus by the collar lemma \cite{Bu}. This contradicts the length bound by Cauchy--Schwarz on circles in that annulus, since the area is bounded. By compactness of the thick part \cite{Mu}, identify a subsequence of the hyperbolic surfaces with one smooth surface so that the hyperbolic metrics $h_i$ converge smoothly to $h_*$. The isometries $\tau_i$ converge smoothly on a further subsequence to an orientation reversing isometric involution $\tau_*$. This follows in normal coordinates from compactness of the possible images of one orthonormal frame and the exponential map formula, continued over a finite cover. The limit is free. Otherwise a point and its $\tau_i$-image at distance tending to zero would have a unique short segment whose midpoint is fixed by $\tau_i$.

For large $i$ let $\phi_i(p)$ be the $h_*$-midpoint of $p$ and $\tau_*\tau_i(p)$. It satisfies $\phi_i\tau_i=\tau_*\phi_i$ and tends smoothly to the identity, so is a diffeomorphism with dilatation tending to one. Push forward the original metrics, then dominate them in the conformal structure of $h_*$ using the larger singular length factor. This increases area by at most the maximal dilatation factor and preserves the lower bound for distances. Approximate the invariant continuous factors from above by smooth invariant ones. The infimum on this pair is therefore $a$. This proves (ii) without asserting attainment by any single metric. Finally an odd map of energy less than $4\pi+\eps_*$ would contradict (ii) by Theorem~\ref{thm:closedA} and conformal invariance of energy.
\end{proof}

\appendix
\section{Seams and smooth majorants}\label{app:seams}
We give the regularity details used in the two cutting arguments. Start with a finite surface assembled from smooth pieces with Lipschitz positive metrics, glued isometrically along smooth boundary arcs. At vertices we allow finitely many sectors of positive angle, with the usual piecewise smooth corner convention. The metric is the induced length metric. A free isometric involution need not preserve a chosen subdivision.

Here is a construction of the charts in Definition~\ref{def:adm}. Away from vertices, parametrize an edge by arclength and match unit normals on the two sides. The associated one-sided coordinate maps can be taken $C^{1,1}$, so the combined tensor is Lipschitz across the edge. More explicitly, start with the line in a planar half disk. Prescribe its map to the boundary and its differential to take the standard frame to the tangent and chosen normal. These Lipschitz first jets satisfy the quadratic Taylor remainder bound. The $C^{1,1}$ extension theorem (see \cite{Le}) applied component by component and the inverse function theorem give the desired chart.

At a vertex do the same from each planar sector of the appropriate angle. Use isometric differential data for both rays, taking a common linear isometry at the vertex in each sector. The compatibility along a ray follows as above. Across the rays it follows by taking Taylor expansions at the common endpoint, since the sum of the distances to that endpoint is bounded by a constant times the distance between points on distinct rays. Sectors may first be split by interior arcs. Thus the developed metric on the punctured Euclidean cone is locally Lipschitz and differs from the flat cone tensor by $O(r)$ in orthonormal frames at radius $r$. Its completion has that cone as metric tangent. Angle $2\pi$ gives an ordinary Lipschitz metric chart. The other tips are intrinsic and form an invariant finite set.

Transition isometries on the regular part are $C^1$ by the local Riemannian isometry theorem \cite[Theorem~2.2]{MT}, applied with a H\"older exponent in $(0,1)$. For the quotient use regular charts lifted from either sheet. Around each exceptional point use one cone chart with its angular parameter linearly rescaled to period $2\pi$. The tensor in the resulting disk is uniformly elliptic and continuous off the center, and the transitions to regular charts are $C^1$. This defines a $C^1$ structure downstairs. Take a compatible smooth structure \cite[Chapter~2]{Hi} and lift it to the cover. This proves the asserted compatibility, including smoothness of the deck transformation. For the double in Lemma~\ref{lem:double} the boundary normal coordinates there suffice directly.

Finally, on any fixed pair of Definition~\ref{def:adm} there are smooth invariant majorants $g_i\ge g$ converging locally uniformly off the exceptional points, with a common ellipticity bound relative to a fixed smooth background. Enlarge the exceptional set to be invariant. On the complement of shrinking coordinate disks smooth the continuous tensor with arbitrarily small uniform error and add a multiple of the background to dominate the error. Join to a fixed large multiple inside smaller disks by a partition of unity and average with the involution. The majorization and all the bounds are preserved. Areas and energies of fixed Lipschitz maps converge by dominated convergence. The distances converge uniformly as well. They dominate the original distances, and for endpoints away from the exceptional points one tests with almost minimizing curves in the punctured surface. Equicontinuity and compactness give the full assertion. For a continuous positive conformal factor the same majorization can be performed within its class.

\section*{AI use declaration}
OpenAI ChatGPT and Codex provided substantial mathematical and writing assistance throughout this paper. Their contributions included developing and testing the signed fibre identity and the symmetric two-point comparison in Sections~\ref{sec:id}--\ref{sec:B}, the inverse circle and cutting arguments in Section~\ref{sec:conf}, the flat norm cutoff and the signed moment estimates in Sections~\ref{sec:flat}--\ref{sec:small}, and the comparisons in Sections~\ref{sec:green}--\ref{sec:first}. They assisted with the application in the introduction, the double in Section~\ref{sec:setting}, the regularity argument in Appendix~\ref{app:seams}, literature searches, revisions and checks of the proofs. In particular, the restriction to two good variables and the use of finite unions of small balls arose in the course of these revisions. The text was primarily AI-generated. Some parts have been checked and understood by a human. The proofs do not depend on numerical experiments.

\end{document}